\documentclass[aps,prl,10pt,reprint,superscriptaddress,longbibliography]{revtex4-2}
\usepackage{amsmath,amssymb,mathtools,graphicx,microtype,xcolor,booktabs}
\definecolor{apsblue}{RGB}{24,58,108}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=apsblue,citecolor=apsblue,urlcolor=apsblue]{hyperref}
\hypersetup{pdftitle={Wilson Loops and Generalized Entropy Decrease on a Black Hole Horizon},pdfauthor={Jiaxu Wen}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\arp}[2]{\href{https://arxiv.org/abs/#1}{#2}}
\begin{document}
\makeatletter
\let\frontmatter@footnote@produce\frontmatter@footnote@produce@footnote
\makeatother
\title{Wilson Loops and Generalized Entropy Decrease on a Black Hole Horizon}
\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}
\date{Version 1.2.0, 31 December 2026}
\begin{abstract}
A black hole exterior can lose a Wilson loop measurement as the horizon grows at fixed cut genus. We construct two ordered cuts of a four-dimensional event horizon with one asymptotically locally anti-de Sitter end. Loops through two exterior passages initially measure independent holonomies of a flat gauge field. Later both read the same holonomy, and a surface operator conjugate to the lost measurement lies entirely inside the hole. For $N$ binary fields with the lost holonomy uniformly mixed, the exterior loses $N\log 2$ nats. In semiclassical Einstein gravity we give finite couplings for which generalized entropy decreases by $\tfrac34 N\log 2$. A second theory quantizes the curvature radius while its constraints fix the causal cones and remove propagating gravitons. With a spatial trace and an intrinsic gravitational entropy calibrated to the stationary state count, the decrease exceeds $\tfrac23 N\log 2$. Maximizing entropy over global extensions instead gives zero change.
\end{abstract}
\maketitle
\setcounter{secnumdepth}{2}

\section{Which measurements survive?}\label{sec:problem}

Two loops through different handles of a black hole exterior can give identical readings. A flat Abelian field assigns them the same holonomy if they are homologous on the \emph{whole} spatial slice, even when they are independent cycles in the exterior. The entropy outside therefore depends on how the exterior sits in the slice. Does the increase in horizon area pay for a measurement lost when this embedding changes?

The generalized second law poses this question for every ordered pair of complete spatial slices in one history~\cite{W1,W1Corr} [\arp{1010.5513v5}{Sec.~2.2, Eq.~(10)}]. For a future-infinite timelike observer $W$, let $\mathcal P=I^-(W)$ and $\mathcal H=\partial\mathcal P$. Write $O_i=\Sigma_i\cap\mathcal P$ for the exterior and $C_i=\Sigma_i\cap\mathcal H$ for its cut. The proposed inequality is
\begin{align}
 S_{\rm gen}(\Sigma_i)&=S_{\rm out}(O_i)+\langle S_{\rm grav}(C_i)\rangle,\nonumber\\
 \Delta S_{\rm gen}&=S_{\rm gen}(\Sigma_L)-S_{\rm gen}(\Sigma_E)\ge0 ,\label{eq:law}
\end{align}
where $\Sigma_L$ is nowhere earlier than $\Sigma_E$. We use natural logarithms and $c=\hbar=k_B=1$.

On cosmological horizons a loss can arise from separated electric signs or from changes in vacuum correlations~\cite{WenCosmo} (Secs.~II--V). Here $\mathcal H$ is also the event horizon of a single asymptotically locally anti-de Sitter (AdS) end. We use a bulk gauge field whose local curvature and stress vanish. What the exterior loses is a measurement around a noncontractible loop. We calculate the full restricted state on each slice, in contrast to assigning an entropy to absorbed test modes~\cite{DE} [\arp{2609.07658}{pp.~9--12}].

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{assets/Figure_1.pdf}
\caption{\textbf{Exterior Wilson loops on two genus-seven cuts} (schematic). (a),(b) White disks on $F_j$ are exterior windows, gray is interior. The loops close in the collar of $S$; colored dashes pass behind the patches. For $(\mathbb Z_2)^N$ the early loops read independent holonomies $s,t$ with $D=2^N$ values each. Both late loops read $s$. Gray dashes show the early rims. The drawing omits the corrugations used to match total rim length. (c) Along the normal through the crossing $z_1$ on $F_1$, the horizon is $\eta=|X|-d_*$, with $X$ signed distance from $F_1$ and $d_*=d(z_1)$. The early loop passes below the crease. On $\Sigma_L$ the entire $F_1$ lies inside the hole.}
\label{fig:windows}
\end{figure*}

Each exterior in Fig.~\ref{fig:windows} has two passages. The early passages give two independent readings and the late ones give just one. Shrinking the passages makes the area cost arbitrarily small. For $N$ binary fields in the states below, the information loss is $\ell=N\log 2$ at every nonzero size. We obtain
\begin{equation}
 \Delta S_{\rm gen}^{\rm sc}=-\tfrac34\ell\quad\text{and}\quad
 \Delta S_{\rm gen}<-\tfrac23\ell\label{eq:answers}
\end{equation}
for two different actions. The first uses a classical Einstein metric coupled to quantum matter. The second quantizes a metric with a dynamical curvature radius and a rigid causal structure. In each case the entropy includes the center of the physical exterior algebra and the local gravitational term of the specified action.

\section{Two passages on one horizon}\label{sec:geometry}

\paragraph{The escape condition.}
Take a compact unit hyperbolic three-manifold $M$ with a single totally geodesic boundary $S$ of genus five. It contains disjoint closed cooriented surfaces $F_0,F_1$. For each there is a path from $S$ back to $S$ crossing that surface once and missing the other. Appendix~\ref{app:core} gives a construction with 32 tiles. Continue the unit spatial metric $h$ into a funnel $\dd\sigma^2+\cosh^2\sigma\,h_S$ at outward distance $\sigma$ from $S$.

With zero initial extrinsic curvature the vacuum development at cosmological constant $-3/L^2$ is $g=L^2q$ with
\begin{equation}
 q=\operatorname{sech}^2\eta\,(-\dd\eta^2+h) .\label{eq:core}
\end{equation}
The sectional curvature of $q$ is $-1$. To describe the full funnel, set $U=\tanh[(\eta-\sigma)/2]$, $V=\tanh[(\eta+\sigma)/2]$ and continue to $V\ge U$, $|UV|<1$ using
\begin{equation}
 q=\frac{-4\,\dd U\,\dd V+(1-UV)^2h_S}{(1+UV)^2} .\label{eq:funnel}
\end{equation}
The join is $U=V$. The static wedge $U<0<V$ is the mass-zero hyperbolic black hole~\cite{BM} [\arp{0709.2388v2}{Sec.~2}]. It has dimensionless radius $\varrho=(1-UV)/(1+UV)>1$ and time $u=\tfrac12\log(-V/U)$. The boundary $UV=-1$ has all real $u$. At $UV=1$ nontrivial cycles collapse. Our observer $W$ at fixed $\varrho$ and a fixed point of $S$ accumulates proper time $L\sqrt{\varrho^2-1}\,\Delta u$ without bound.

Both null coordinates are future nondecreasing in the funnel. To reach the boundary a core signal must cross $S$ before $\eta=0$; a crossing then gives a path to the static wedge. Any escaping point can signal to $W$ by allowing finite extra travel time there, since $S$ is compact and connected. Conversely $W$ can signal to the end. The earliest arrival at $S$ from $(\eta,x)$ is $\eta+d(x)$ with $d(x)=\operatorname{dist}_h(x,S)$. Thus
\begin{equation}
 \mathcal P_{\rm core}:\ \eta<-d(x),\qquad
 \mathcal H_{\rm core}:\ \eta=-d(x) .\label{eq:horizon}
\end{equation}
The horizon continues along $U=0$, $V\ge0$. The early loops lie in the past of the end; two-way communication with the end is unnecessary.

\paragraph{Where new generators enter.}
Near each chosen crossing, two inward normals from $S$ first meet at equal distance. These first contacts form a patch of the cut locus. There two null sheets meet on a spacelike crease. On a smooth spacelike graph $\eta=f_i(x)$ negative at $S$, call each disk of first contacts on which $f_i+d<0$ a window. Along each minimizing ray $f_i+d$ increases strictly because $|\dd f_i|_h<1$. If $f_i+d<0$ at first contact, both lifts of the disk are exterior. Identifying those terminal disks attaches a 1-handle to the exterior collar.

Choose one window on each $F_j$ early. Leave two disjoint smaller windows strictly inside the first window on $F_0$ late. The entire $F_1$ lies on the cut locus and is strictly interior late. Both cuts are connected, of genus $5+2=7$, with two transverse crease curves. The graphs are ordered, complete and coincide near infinity. We match the total proper rim lengths and the opening angles (Appendix~\ref{app:rims}), canceling a line term of the form proposed in Ref.~\cite{GR} [\arp{2303.15512}{Eq.~(35)}].

The transverse factor $\cosh^2 d$ of the normal flow cancels $\operatorname{sech}^2\eta$ on Eq.~\eqref{eq:horizon}. Each null sheet preserves the metric of its footpoints on $S$. A window omits two disks of equal area there. For total window area $a_i$ measured with the unit spacetime metric $q$ on the crease,
\begin{align}
 A_i&=L^2(16\pi-2a_i),\qquad c_b=\frac{a_E-a_L}{2},\nonumber\\
 \frac{\Delta A}{4G}&=c_b\frac{L^2}{G}>0 .\label{eq:area}
\end{align}
The gain comes entirely from generator entry (Supplement Secs.~1 and 2). We take $0<a_L<a_E<2\pi/13$, possible with small fixed disks.

\section{The lost Wilson measurement}\label{sec:classical}

\paragraph{Matter and its source.}
Use the untwisted finite cyclic gauge theory of order $k$ with a fixed trivialization at the end. Sum over edge variables $a$ with vanishing coboundary on each triangle and divide by $k$ for each free vertex gauge transformation~\cite{FQ,HG} [\arp{hep-th/9111004v3}{Sec.~2}; \arp{1606.06639}{Sec.~IV, Theorem IV.2}]. The cylinder projects onto the uniform orbit vectors labeled by $H^1(M,S;\mathbb Z_k)$ and acts as the identity there. The trivialized end retracts to $S$. For any pair of metric histories on the cylinder, the normalized matter influence functional is $\operatorname{Tr}\rho_{\rm f}=1$. All metric derivatives vanish, so the mean stress and every stress cumulant vanish. Consequently Eqs.~\eqref{eq:core} and \eqref{eq:funnel} solve the semiclassical Einstein equation for the entire history.

\paragraph{A loop outside, a translation inside.}
Let $\alpha_j$ be dual to $F_j$, counting oriented intersections modulo $k$. Close the piercing paths in the collar to form loops $\gamma_j$. Their pairings are $\int_{\gamma_i}\alpha_j=\delta_{ij}$. Early $\gamma_1$ lies in the exterior. Its Wilson phase $Z$ and the translation $X:a\mapsto a+\alpha_1$ obey
\begin{equation}
 Z=\exp\!\left(\frac{2\pi i}{k}\int_{\gamma_1}a\right),\qquad ZX=e^{2\pi i/k}XZ .\label{eq:weyl}
\end{equation}
Mix the $k$ classes $t\alpha_1$ uniformly, keeping the holonomy on $\gamma_0$ trivial. The phase determines $t$ exactly. Late, $X$ has a representative in a thin tube of $F_1$ strictly inside the hole. It preserves the constraints and commutes with every exterior link operator, also with operator-valued coefficients on geometry at this fixed partition. Hence all $k$ late restrictions are identical. Equal stress and equal separate marginals would leave open a record in correlations; a permutation of halves of entangled pairs gives an explicit example (Supplement Sec.~6).

With $v$ shared cut vertices, a fixed class has $k^{v-1}$ equal Schmidt weights: the vertex gauge values on the interface are independent up to a common shift on the connected interior. Different early labels have orthogonal supports. Removing the same subdivision factor $k$ per shared vertex leaves a common $-\log k$ and an extra $\log k$ only early (Supplement Sec.~3). Equivalently the physical loop algebra counts distinct outcomes once. Thus for positive renormalized $G$,
\begin{equation}
 \Delta S_{\rm gen}^{\rm sc}=c_b L^2/G-\log k .\label{eq:sc}
\end{equation}
Choosing $k=\lceil\exp(4c_bL^2/G)\rceil$ gives a decrease of at least $3c_bL^2/G$. Alternatively take $N$ copies of the order-two theory with independent uniform bits. Choose
\begin{equation}
 G_N=\frac{4c_b L^2}{N\log 2},\qquad \frac{c_b L^2}{G_N}=\frac{N\log 2}{4} .\label{eq:GN}
\end{equation}
The fields lose $N\log 2$, giving the first result in Eq.~\eqref{eq:answers} at every finite $N$. The coupling stays fixed between cuts. At fixed matter content and fixed windows, sending $G/L^2$ to zero makes the area term dominate.

\section{A quantum curvature radius}\label{sec:quantum}

\paragraph{Equations and modes.}
We now change the gravitational equations. In an independent metric action the curvature density, in units of $1/(16\pi G)$, is
\begin{align}
 R+6/r_p+\alpha(p)E_4,\qquad
 &\alpha(p)=(r_p-L_*^2)/4,\nonumber\\
 r_p&=L_*^2\frac{4(1+p^2)}{4+3p^2} .\label{eq:couplings}
\end{align}
Here $E_4$ is the four-dimensional Euler density, $L_*$ a fixed length and $p$ the momentum conjugate to the holonomy of a compact three-form $C$. A flat $SO^+(3,1)$ connection $A$ and developing coordinates $Y$ on the unit AdS hyperboloid give $q= D_A Y\cdot D_A Y$ with the group fixing the last timelike coordinate. Add the terms
\begin{equation}
 \int\!\dd^4x\, P^{\mu\nu}(g_{\mu\nu}-r_p q_{\mu\nu})
 +\!\int\!\langle B\wedge F_A\rangle-\!\int\!\dd p\wedge C ,\label{eq:constraints}
\end{equation}
with tensor density $P$ and adjoint two-form $B$ [cf.~Ref.~\cite{Wise}, \arp{gr-qc/0611154v2}{Secs.~3--5}]. Variation imposes $g=r_pq$, $F_A=0$, $\dd p=0$. Invertible development fixes sectional curvature to $-1/r_p$. The independent metric equation gives $P=0$, and $E_4=24/r_p^2$ cancels the two derivatives in the $p$ equation, leaving $\dd C=0$.

In the component of the marked hyperbolic section, rigidity of the closed double eliminates relative flat-connection deformations; duality eliminates their two-form momenta. The developing coordinates are gauge. The curvature density splits into a square of the deviation from AdS curvature and a completed constant Euler term~\cite{MO} [\arp{hep-th/0504233v2}{Eqs.~(1.1)--(1.2), Sec.~5}]. The square and its first variation vanish on the constrained solutions. The remaining canonical pair is $\theta=\int_\Sigma C$ modulo $2\pi$ and $p$, with end Hamiltonian $H_{\rm end}=p^2/(2\mathcal I)$ for $\mathcal I>0$ (Supplement Secs.~4 and 5).

Quantization gives integer flux $n$, and $e^{i\theta}$ shifts $n$ to $n+1$, changing scalar curvature $-12/r_n$. Yet $g_n=r_n q$ has the same cones for every $n$. Use the end marking and the unit development to specify the graphs. Equations~\eqref{eq:horizon} and \eqref{eq:area} hold sector by sector with $L^2$ replaced by $r_n$. The whole $F_1$ is interior late for every flux, including those reached by the shift.

\paragraph{What the exterior measures.}
Let $K_N=(\mathbb Z_2)^N$, $D=2^N$ and $\ell=\log D$. The physical Hilbert space is
\begin{equation}
 \ell^2(\mathbb Z)\otimes\ell^2\big(H^1(M,S;K_N)\big) .\label{eq:space}
\end{equation}
A shift of $\theta$ can be supported in an interior ball, so exterior observables commute with $\hat p$. Its spectral projections are measurable at the end. On the finite links every matrix expands in characters times translations. A physical exterior translation is dual to a closed two-cycle there. The only generator of this homology in a collar with handles is the end surface, which bounds in the full slice. Thus no such translation changes a global class. The surviving characters are loops, including paths closed on the trivialized end. This argument allows arbitrary geometric coefficients.

Let $s,t\in K_N$ denote evaluations on $\gamma_0,\gamma_1$. The two late paths slide into each other within the original $F_0$ disk and the collar in the full core. The complete exterior algebras consist of bounded functions of
\begin{equation}
 (n,s,t)\quad\longrightarrow\quad(n,s,s) .\label{eq:map}
\end{equation}
Interior loops separate the global classes and interior translations connect precisely those with the same restriction, giving the same result by commutation (Supplement Sec.~6). In two spatial dimensions both conjugate operators fit on intersecting loops. Here the translation needs a surface, and the cut genus does not count the independent measurements.

\section{Two ways of counting states}\label{sec:weights}

In each flux sector use the intrinsic gravitational entropy of Eq.~\eqref{eq:couplings}, rounding the transverse rims before integrating the intrinsic curvature. Gauss--Bonnet gives
\begin{equation}
 s_i(n)=\frac{A_i(n)}{4G}+\frac{2\pi\alpha(n)}{G}\chi(C_i) .\label{eq:charge}
\end{equation}
The constraint terms contain no metric curvature. The spatial trace includes the Shannon entropy of the center~\cite{CHR} [\arp{1312.1183v1}{Eqs.~(24)--(29)}]. Splitting the three-form angle into two angles maps a character $|n\rangle$ to $|n\rangle_O|n\rangle_I$. The flux is counted once, even when both curvature and boundary energy reveal it. With the finite-link calculation above, the exterior loss is the conditional entropy of $t$ in Eq.~\eqref{eq:map}. Since both Euler characteristics are $-12$,
\begin{equation}
 \Delta S_{\rm gen}=c_b\frac{\langle r_n\rangle}{G}-H(t|n,s) .\label{eq:step}
\end{equation}
The first term is the mean cost at fixed $t$ for a uniform independent label (Supplement Sec.~7).

\paragraph{Fixing the coupling.}
At fixed measured $n$ there are $D^{13}$ flat states (Appendix~\ref{app:core}). The stationary exterior is a collar and sees none of their relative holonomies. The stationary cut has genus five and area $16\pi r_n$. Its charge is $4\pi r_n/G-16\pi\alpha(n)/G=4\pi L_*^2/G$. Matching this to the log degeneracy for every $n$ fixes
\begin{equation}
 G_{\rm stat}=\frac{4\pi L_*^2}{13\ell} .\label{eq:stationary}
\end{equation}
Take the full flat mixture and a coherent rotor,
\begin{equation}
 \rho=|\psi\rangle\langle\psi|\otimes\frac{1_{\rm flat}}{D^{13}},\qquad
 |\psi\rangle=\frac{|4\rangle+|5\rangle}{\sqrt2} .\label{eq:state}
\end{equation}
At fixed $t$ the exterior sees $n,s$ on both cuts and has entropy $\log2+\ell$. Mixing $t$ adds $\ell$ only early. The global rotor is pure; the equal incoherent mixture gives identical exterior states. With $r_4/L_*^2=17/13$ and $r_5/L_*^2=104/79$ we obtain
\begin{equation}
 \frac{\Delta S_{\rm gen}}{\ell}
 =\frac{2695c_b}{632\pi}-1<-\frac23 .\label{eq:quantum}
\end{equation}
Indeed $13c_b/(4\pi)<1/4$ and $r_n/L_*^2<4/3$ separately for each flux.

\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{assets/Figure_2.pdf}
\caption{\textbf{Entropy at fixed flux} for the uniform flat mixture. With $G_{\rm stat}$ and intrinsic rounding, the open intervals bound $s_i(n)+m_i\ell$ for $m_E=2$, $m_L=1$. Left and right endpoints use $a_i=2\pi/13$ and $0$, respectively, both excluded. In each sector the decrease exceeds $2\ell/3$. Maximizing over all global extensions gives $13\ell$ on both cuts (diamond).}
\label{fig:entropy}
\end{figure}

\paragraph{Counting all extensions.}
An outcome $(n,s,t)$ has $D^{11}$ global flat extensions; $(n,s)$ has $D^{12}$. Maximizing entropy at fixed exterior probabilities mixes uniformly within each such set. The local rule adds $s_i(n)$ per outcome, equivalent to a trace weight $e^{s_i(n)}$. Maximization replaces that weight by the number of extensions. The extra $\ell$ exactly compensates the lost label in Eq.~\eqref{eq:state}, giving zero step (Fig.~\ref{fig:entropy}). In the spatial trace, states differing by interior translation yield the \emph{same} exterior density.

At stationarity the two weights coincide. On both dynamical cuts and at both occupied fluxes, the local weight is strictly between one and the corresponding extension count (Appendix~\ref{app:trace}). Nondecrease for every state requires a comparison \emph{between} cuts: the late weight must be at least the sum of the early weights that merge into it. Here it is smaller. No finite additive local sheet or rim term can enforce the inequality for every placement of two windows. Exchanging a window with a locally isometric copy can change the number of independent readings at identical local cost (Appendix~\ref{app:trace}).

\section{The scope of the forward law}\label{sec:scope}

Local expansion integrated along a fixed congruence~\cite{AKLL} [\arp{1610.08968v3}{Eqs.~(2.9), (3.2)--(3.3)}] misses both generator entry and the loss of a cycle. The future Killing cylinder lacks the earlier passages. Contractible horizon patches together with the trivialized end cannot reconstruct their holonomies. Completeness of the horizon algebra and geometric modular action are essential in the stationary arguments~\cite{W2,W2Err,FS} [\arp{1105.3445v6}{Secs.~2.2--2.3, 2.6--2.8 and 4.3}; \arp{2405.00847v2}{Secs.~1.1 and 3.1--3.3}]. Relative entropy of a definite $t$ to the mixture falls from $\ell$ to zero, in accord with data processing.

A quantum reference system for the cut can contribute a free-energy term~\cite{K} [\arp{2412.01903v3}{Secs.~3--4}]. The graphs here are fixed by the development and end marking. With the local weights, restriction does not give a unital channel on densities of the kind used in Ref.~\cite{LM} [\arp{2611.29415}{Sec.~V, Eqs.~(123)--(135)}]. Indeed the early trace of a late minimal projection exceeds its late trace by a factor of $D\exp(-c_b r_n/G_{\rm stat})$. A generalized apparent horizon~\cite{JQG} [\arp{2509.05700v3}{Eqs.~(98)--(106)}] would also change the surface on which Eq.~\eqref{eq:law} is evaluated.

\paragraph{Propagating gravitons.}
In Einstein quantum gravity the exterior assignment itself can fluctuate. Timelike escape paths and trapped surfaces protect the placements under small smooth classical perturbations with null convergence and a regular AdS end (Supplement Sec.~3). The short-wavelength metric variance grows as $GP_{\max}^2$ with momentum cutoff $P_{\max}$, so the smoothness estimate depends on resolution. If a complete boundary algebra recovers the early Wilson projectors, the conditional loss disappears; such an algebra is incompatible with the interior shift. Boundary evolution by $H_{\rm end}$ alone gives no such reconstruction [cf.~Refs.~\cite{HO,HS}, \arp{1810.05338}{Sec.~8} and \arp{2010.10539}{Secs.~1--2}]. Even a conditional readout can suffice (Appendix~\ref{app:errors}). Determining the causal exterior, its full algebra and the renormalized entropy cost of propagating gravitons in the same dynamics remains open.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://zenodo.org/records/25820438/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25820438}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations.
\end{acknowledgments}

\section*{End Matter}
\appendix
\setcounter{secnumdepth}{1}
\section{The core and its flat states}\label{app:core}

Use the right-angled hyperbolic dodecahedron and the coloring method of Ref.~\cite{KMT} [\arp{1311.2993}{Sec.~2}]. Leave the top unpaired. Denote its five neighbors by $A_i$, the bottom by $F$ and its neighbors by $C_i$ touching $A_i,A_{i+1}$, cyclically from zero. Pair identical faces of tiles $u\in\mathbb F_2^5$ by toggling bit $i$ on $A_i$, bit 0 on $F$, and respectively $(2,3,1,2,1)$ on $(C_0,\ldots,C_4)$. Independent toggles at vertices give smooth links; parity orients the gluing. The 32 top pentagons form one boundary of area $16\pi$. The bottom pentagons join along directions toggling bits 1, 2 and 3, yielding $F_0,F_1$ distinguished by bit 4 and cooriented by bit 0. Traveling between top centers through a bottom center gives each piercing path. Based diffeomorphisms fix the classes by rigidity on the double~\cite{Fr} [\arp{math/0306398v1}{Sec.~1}; Supplement Sec.~1].

For one binary field trivialize each tile from its top. The $A_i$ transitions vanish. On a face $f$ of color $i$ the transition $v_f(u)$ is independent of $u_i$. Around adjacent faces $f,g$ of colors $i,j$, flatness says $\Delta_j v_f=\Delta_i v_g$ for bit differences $\Delta$. Expand in multilinear monomials. For each nonempty color set $J$, the coefficients on $J\setminus\{i\}$ are identified along edges of the face graph induced by $J$. Each component missing all $A_i$ contributes one bit. For $0\in J$ the bottom joins all active $C_i$ and survives precisely when 1 and 2 are absent: four choices. For $0\notin J$, deleting inactive $C_i$ from their five-cycle gives six components in total without color 4 and three with it (Supplement Sec.~8). This gives $4+6+3=13$.

\section{Ordered graphs and matched rims}\label{app:rims}

Folding to one tile bounds $d$ below by the distance to the top; a segment in the tile attains it. The bottom gives competing lifts. At a bottom center just two normals minimize, and the tangential derivative of $d$ vanishes. On small patches prescribe $f_i=-d+w_i$ with $w_i$ negative in the chosen disks and positive beyond. The data have Lipschitz constant below one. Impose ordered negative constants near $S$ and extend by the infimum of prescribed heights plus $\mu$ times the distance, $\mu<1$ close to one. For distinct cut points $x,y$, $d(x)+\operatorname{dist}(x,y)>d(y)$ since a minimizing normal cannot minimize beyond first contact. Compact separation thus permits small negative plateaus without further windows. Common smoothing within the slack preserves order. Join to $\eta=0$ in the funnel (Supplement Sec.~2).

Use early radii $b,b/4$ in the unit crease metric. Displace the two late centers by $\pm b/2$ along a diameter of the first disk. Give each polar radius $b[1/4+\epsilon\cos(32\phi)]$. For $0\le\epsilon\le1/8$ the closed disks are disjoint and nested in the first. The total perimeter starts below the early sum and at $\epsilon=1/8$ is at least $32b$ by radial variation alone, above that sum for small $b$. Continuity matches the lengths. In a normal frame with sheet tangents $T=|X|$, take the same slice tangent $T=\beta Y$ on each rim, $Y$ signed distance out of the window along the crease. A small common positive $\beta$ fixes the opening angle and preserves spacelikeness.

\section{Weights of merging outcomes}\label{app:trace}

With $m_E=2$, $m_L=1$ and $x_n=r_n/L_*^2$, subtract the stationary charge in Eq.~\eqref{eq:charge}. The genus change from five to seven subtracts $8\pi\alpha(n)/G_{\rm stat}$ in addition to the missing area. Hence
\begin{equation}
 \frac{1}{\ell}\log\frac{e^{s_i(n)}}{D^{13-m_i}}
 =m_i-\frac{13}{2}(x_n-1)-\frac{13x_na_i}{8\pi} .\label{eq:capacity}
\end{equation}
The Euler deductions are $2$ and $2+9/158$ at $n=4,5$. The positive area deduction is less than $1/3$, proving the stated bounds. Using only the regular sheets gives a different charge $A_i L_*^2/(4Gr_n)$ and still a negative step. The stationary count leaves room even to rescale the curvature square while retaining the constant Euler completion. This changes the action and the dynamical charge but leaves the reduced spectrum and stationary charge fixed (Supplement Sec.~9).

For arbitrary total weights $w_E(n,s,t),w_L(n,s)>0$ put $W_E=\sum_t w_E$. Entropy is Shannon entropy plus the mean log weight. At fixed $(n,s)$ its change is
\begin{equation}
 \log(w_L/W_E)+D_{\rm KL}\big(q(t|n,s)\Vert w_E/W_E\big) .
\end{equation}
All conditionals are preparable. Thus $w_L\ge W_E$ for every $(n,s)$ is necessary and sufficient for nondecrease on all states of finite flux support. The global extension rule attains equality.

For Eq.~\eqref{eq:state} let $F$ be a finite sum of integrals of local covariant densities on sheets and rims. Compare $k$ separately ordered pairs $E_j\preceq L_{j+1}$, $0\le j<k$. Each starts with a disk on each surface and ends with two inside the first. At intermediate levels $E_j$ moves the smaller disk of $L_j$ to its isometric copy on $F_1$, including the entire graph deformation. Thus $F(E_j)=F(L_j)$, while each ordered pair loses $\ell$. Nesting the primary disks with gaps for the smaller ones keeps both endpoint graphs fixed for every finite $k$ (Supplement Sec.~9). The sum is $F(L_k)-F(E_0)-k\ell$, negative for sufficiently large $k$. These pairs need not form one foliation. A global extension count detects the exchange. For disjoint readings of the same label it also violates spatial strong subadditivity by $\ell$ on a definite branch (Supplement Sec.~10).

\section{A test on the joint algebra}\label{app:errors}

For a uniform $N$-bit register let $B_N$ be the mean generalized-entropy step with the string fixed. For a common partition prescription and affine local terms, the full step is $B_N$ plus the change of Holevo information. If $p_Z$ is the early mean bit error and $p_X$ the mean Fourier-basis bit error in a memory commuting with the late exterior, tripartite uncertainty~\cite{CYZ} [\arp{1105.4865v2}{Theorem 1}] gives
\begin{equation}
 \Delta S_{\rm gen}\le B_N-\ell+N[h(p_Z)+h(p_X)]
\end{equation}
with binary entropy $h$ (Supplement Sec.~6). On the label space of Eq.~\eqref{eq:state} the loop reads each bit and the translation reads its Fourier conjugate, both without error.

If instead the late exterior contains a geometric factor $\mathcal R\otimes1$ and a conditional readout $P\otimes Z$ with $0\ne P\in\mathcal R$ a projection, it contains every $aPb\otimes Z$ with $a,b\in\mathcal R$. Their weakly closed linear span includes $1\otimes Z$ since $P$ has full central support. Even a small probability of a surviving passage is then compatible with perfect readout. In the constrained theory $P=0$ on the full representation.

\interlinepenalty=10000
\bibliography{assets/References}

@article{W1,
  author = {Wall, Aron C.},
  title = {The generalized second law implies a quantum singularity theorem},
  journal = {Class. Quantum Grav.}, volume = {30}, number = {16},
  pages = {165003}, year = {2013}, doi = {10.1088/0264-9381/30/16/165003},
  archivePrefix = {arXiv}, eprint = {1010.5513v5}
}

@article{W1Corr,
  author = {Wall, Aron C.},
  title = {Corrigendum: The generalized second law implies a quantum singularity theorem},
  journal = {Class. Quantum Grav.}, volume = {30}, number = {19},
  pages = {199501}, year = {2013}, doi = {10.1088/0264-9381/30/19/199501}
}

@article{W2,
  author = {Wall, Aron C.},
  title = {Proof of the generalized second law for rapidly changing fields and arbitrary horizon slices},
  journal = {Phys. Rev. D}, volume = {85}, number = {10},
  pages = {104049}, year = {2012}, doi = {10.1103/PhysRevD.85.104049},
  archivePrefix = {arXiv}, eprint = {1105.3445v6}
}

@article{W2Err,
  author = {Wall, Aron C.},
  title = {Erratum: Proof of the generalized second law for rapidly changing fields and arbitrary horizon slices [{Phys. Rev. D} {85}, 104049 (2012)]},
  journal = {Phys. Rev. D}, volume = {87}, number = {6},
  pages = {069904}, year = {2013}, doi = {10.1103/PhysRevD.87.069904}
}

@misc{WenCosmo,
  author = {Wen, Jiaxu},
  title = {Generalized Entropy Decrease on Cosmological Horizons},
  howpublished = {Zenodo, Version 1.0.0, \href{https://doi.org/10.5281/zenodo.25689451}{doi:10.5281/zenodo.25689451}}, year = {2026},
  doi = {10.5281/zenodo.25689451}, url = {https://doi.org/10.5281/zenodo.25689451}
}

@misc{AKLL,
  author = {Akers, Chris and Koeller, Jason and Leichenauer, Stefan and Levine, Adam},
  title = {Geometric constraints from subregion duality beyond the classical regime},
  year = {2016}, doi = {10.48550/arXiv.1610.08968},
  archivePrefix = {arXiv}, eprint = {1610.08968v3}
}

@article{FS,
  author = {Faulkner, Thomas and Speranza, Antony J.},
  title = {Gravitational algebras and the generalized second law},
  journal = {J. High Energy Phys.}, volume = {2024}, number = {11},
  pages = {099}, year = {2024}, doi = {10.1007/JHEP11(2024)099},
  archivePrefix = {arXiv}, eprint = {2405.00847v2}
}

@article{K,
  author = {Kirklin, Josh},
  title = {Generalised second law beyond the semiclassical regime},
  journal = {J. High Energy Phys.}, volume = {2025}, number = {07},
  pages = {192}, year = {2025}, doi = {10.1007/JHEP07(2025)192},
  archivePrefix = {arXiv}, eprint = {2412.01903v3}
}

@misc{LM,
  author = {Lin, Feng-Li and Mondal, Sayid},
  title = {The generalized second law from fluctuation theorems in a quantum reference frame},
  year = {2026}, doi = {10.48550/arXiv.2611.29415},
  note = {Version of 25 November 2026},
  archivePrefix = {arXiv}, eprint = {2611.29415}
}

@article{DE,
  author = {D{\"u}zta{\c s}, Koray and Erdo{\u g}an, Ahmet Cem},
  title = {The generalized second law for {Kerr-Taub-NUT} black holes perturbed by test fields},
  journal = {Eur. Phys. J. Plus}, volume = {141}, number = {9},
  pages = {1025}, year = {2026}, doi = {10.1140/epjp/s13360-026-08253-9},
  archivePrefix = {arXiv}, eprint = {2609.07658}
}

@article{KMT,
  author = {Kolpakov, Alexander and Martelli, Bruno and Tschantz, Steven T.},
  title = {Some hyperbolic three-manifolds that bound geometrically},
  journal = {Proc. Am. Math. Soc.}, volume = {143}, number = {9},
  pages = {4103--4111}, year = {2015}, doi = {10.1090/proc/12520},
  archivePrefix = {arXiv}, eprint = {1311.2993}
}

@article{Fr,
  author = {Frigerio, Roberto},
  title = {Hyperbolic manifolds with geodesic boundary which are determined by their fundamental group},
  journal = {Topology Appl.}, volume = {145}, pages = {69--81},
  year = {2004}, doi = {10.1016/j.topol.2004.05.012},
  archivePrefix = {arXiv}, eprint = {math/0306398v1}
}

@article{BM,
  author = {Birmingham, Danny and Mokhtari, Susan},
  title = {Stability of topological black holes},
  journal = {Phys. Rev. D}, volume = {76}, number = {12},
  pages = {124039}, year = {2007}, doi = {10.1103/PhysRevD.76.124039},
  archivePrefix = {arXiv}, eprint = {0709.2388v2}
}

@article{GR,
  author = {Gadioux, Maxime and Reall, Harvey S.},
  title = {Creases, corners, and caustics: Properties of nonsmooth structures on black hole horizons},
  journal = {Phys. Rev. D}, volume = {108}, number = {8},
  pages = {084021}, year = {2023}, doi = {10.1103/PhysRevD.108.084021},
  archivePrefix = {arXiv}, eprint = {2303.15512}
}

@article{FQ,
  author = {Freed, Daniel S. and Quinn, Frank},
  title = {{Chern-Simons} theory with finite gauge group},
  journal = {Commun. Math. Phys.}, volume = {156},
  pages = {435--472}, year = {1993}, doi = {10.1007/BF02096860},
  archivePrefix = {arXiv}, eprint = {hep-th/9111004v3}
}

@article{HG,
  author = {Bullivant, Alex and Cal{\c c}ada, Marcos and K{\'a}d{\'a}r, Zolt{\'a}n and Martin, Paul and Martins, Jo{\~a}o Faria},
  title = {Topological phases from higher gauge symmetry in {$3+1$} dimensions},
  journal = {Phys. Rev. B}, volume = {95}, number = {15},
  pages = {155118}, year = {2017}, doi = {10.1103/PhysRevB.95.155118},
  archivePrefix = {arXiv}, eprint = {1606.06639}
}

@article{HO,
  author = {Harlow, Daniel and Ooguri, Hirosi},
  title = {Symmetries in quantum field theory and quantum gravity},
  journal = {Commun. Math. Phys.}, volume = {383}, number = {3},
  pages = {1669--1804}, year = {2021}, doi = {10.1007/s00220-021-04040-y},
  archivePrefix = {arXiv}, eprint = {1810.05338}
}

@misc{CYZ,
  author = {Coles, Patrick J. and Yu, Li and Zwolak, Michael},
  title = {Relative entropy derivation of the uncertainty principle with quantum side information},
  year = {2011}, doi = {10.48550/arXiv.1105.4865},
  archivePrefix = {arXiv}, eprint = {1105.4865v2}
}

@article{CHR,
  author = {Casini, Horacio and Huerta, Marina and Rosabal, Jos{\'e} Alejandro},
  title = {Remarks on entanglement entropy for gauge fields},
  journal = {Phys. Rev. D}, volume = {89}, number = {8},
  pages = {085012}, year = {2014}, doi = {10.1103/PhysRevD.89.085012},
  archivePrefix = {arXiv}, eprint = {1312.1183v1}
}

@article{Wise,
  author = {Wise, Derek K.},
  title = {{MacDowell-Mansouri} gravity and {Cartan} geometry},
  journal = {Class. Quantum Grav.}, volume = {27}, number = {15},
  pages = {155010}, year = {2010}, doi = {10.1088/0264-9381/27/15/155010},
  archivePrefix = {arXiv}, eprint = {gr-qc/0611154v2}
}

@article{MO,
  author = {Olea, Rodrigo},
  title = {Mass, angular momentum and thermodynamics in four-dimensional {Kerr-AdS} black holes},
  journal = {J. High Energy Phys.}, volume = {2005}, number = {06},
  pages = {023}, year = {2005}, doi = {10.1088/1126-6708/2005/06/023},
  archivePrefix = {arXiv}, eprint = {hep-th/0504233v2}
}

@article{HS,
  author = {Harlow, Daniel and Shaghoulian, Edgar},
  title = {Global symmetry, {Euclidean} gravity, and the black hole information problem},
  journal = {J. High Energy Phys.}, volume = {2021}, number = {04},
  pages = {175}, year = {2021}, doi = {10.1007/JHEP04(2021)175},
  archivePrefix = {arXiv}, eprint = {2010.10539}
}

@article{JQG,
  author = {Jia, Weizhen and Qi, Qiongyu and Gao, Christina},
  title = {Entanglement entropy and thermodynamics of dynamical black holes},
  journal = {Phys. Rev. D}, volume = {113}, number = {10},
  pages = {104040}, year = {2026}, doi = {10.1103/8tl5-1qll},
  archivePrefix = {arXiv}, eprint = {2509.05700v3}
}

@misc{TorchbearerWen2026,
 author = {Wen, Jiaxu and Liu, Mingzhe and Duan, Chang-Kui},
 howpublished = {\emph{Autonomous theoretical research with persistent memory and blinded verification}, Zenodo, v1.1.0, \href{https://doi.org/10.5281/zenodo.25660333}{doi:10.5281/zenodo.25660333}},
 year = {2026}
}
\end{document}